\documentclass[11pt]{article}
\usepackage[paperwidth=595bp,paperheight=842bp,left=65bp,right=65bp,top=64bp,bottom=66bp,headheight=16pt,headsep=18pt]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{microtype,amsmath,amssymb,booktabs,tikz,hyperref}
\definecolor{ink}{HTML}{000000}
\definecolor{sea}{HTML}{242424}
\definecolor{warm}{HTML}{666666}
\definecolor{mist}{HTML}{D0D0D0}
\definecolor{grayblue}{HTML}{494949}
\hypersetup{unicode=true,colorlinks=true,urlcolor=sea,linkcolor=sea,pdftitle={Sharp site bounds for odd cycles},pdfauthor={Mack Grenfell and Lukas K\"obis},pdfsubject={Weighted metric inequalities on odd cycles}}

\newcommand{\pagehead}[2]{\newpage{\sffamily\color{sea}\bfseries #1\quad}\textbf{\Large #2}\par\smallskip}
\newcommand{\lead}[1]{\textbf{\color{sea}#1}\enspace}
\newcommand{\cut}{\delta}
\newcommand{\eps}{\varepsilon}

\begin{document}\color{ink}\raggedbottom
\thispagestyle{plain}
{\fontsize{24}{27}\selectfont\bfseries Sharp site bounds for odd cycles\par}
\vspace{4pt}
{\large\color{sea}The penalty threshold, equality cases and stability\par}
\vspace{5pt}
{\rmfamily Mack Grenfell \quad \href{https://orcid.org/0009-0000-9621-2769}{Lukas K\"obis}\hfill {\color{grayblue}\small 17 December 2026}\par}
\smallskip
\lead{Abstract.} We maximise a penalised distance sum over all finite metrics on an odd cycle with a prescribed cap on the number of sites. Below a sharp threshold the optimum increases at odd caps and acquires a family of maximisers at even caps. We classify equality, compute the exact Ptolemy defect and locate the change from square-root to linear stability.

Take $n=2m+1$ labels in cyclic order, $m\ge2$. For a nonconstant list $(z_i)$ put $d_{ij}=d(z_i,z_j)$. A site is a distinct value of $z_i$. Indices are read modulo $n$. Write
\[
 D=\sum_{i<j}d_{ij},\qquad S=\sum_i d_{i,i+1},\qquad
 Q_d(p)=4\sum_{i<j}p_i p_j d_{ij},\qquad C(d)=\max_p Q_d(p).
\]
Here $p$ is a probability vector on labels. We can equivalently aggregate its masses by site. Let $K_r$ be the maximum of $(D-\tau S)/C$ on at most $r$ sites, $2\le r\le n$, with $\tau>0$. At $\tau=1$ the numerator counts exactly the nonconsecutive pairs.

\lead{Theorem 1.} Put $T=m(m+1)-2\tau$. Then $K_2=T$. For $r\ge3$, let $q=2k+1$ be the largest odd integer at most $r$ and $h=m-k$. Put $\theta_k=k(n-k)/2$. For $\tau\ge\theta_k$ we have $K_r=T$. For $0<\tau<\theta_k$,
\[
 \boxed{\quad K_r=T+x^2,\qquad
 2kx+\sqrt{h(h+1)+x^2}=\sqrt{T+x^2},\qquad 0<x<\tfrac12 .\quad}
\]
For a closed form put $c_k=T-h(h+1)$ and $F=T-c_k/2$. Then
\[
 x^2=\frac{c_k^2}{8k^2\big(F+\sqrt{F^2-(1-k^{-2})c_k^2/4}\big)}.
\]
In the latter range $T>h(h+1)$, giving opposite signs at $0$ and $1/2$ after subtraction. The left side grows faster. At the root, $z=x^2$ gives $T=h(h+1)+4k^2z+4kxy$ with $y=\sqrt{h(h+1)+z}$. Squaring yields $(k^2-1)z^2-Fz+c_k^2/(16k^2)=0$. Its derivative at $z$ is $-h(h+1)-2z-2kxy<0$, selecting the stated root. At fixed $x$ the left side decreases with $k$ since successive radicals differ by more than one. Thus an odd step raises the value exactly when $\tau<\theta_k$ for the new cap.

\begin{center}
\begin{tikzpicture}[x=.79cm,y=1cm]
\foreach \i/\z in {2/0,3/.166667,4/.166667,5/.206389493,6/.206389493,7/.220617,8/.220617,9/.228047,10/.228047,11/.233333}{
 \draw[mist] (\i,0)--(\i,{7*\z});
 \node[below,font=\footnotesize\sffamily] at (\i,-.08){\i};
}
\draw[sea,thick] (2,0)--(3,1.16667)--(4,1.16667)--(5,1.44473)--(6,1.44473)--(7,1.54432)--(8,1.54432)--(9,1.59633)--(10,1.59633)--(11,1.63333);
\foreach \i/\z in {2/0,3/.166667,4/.166667,5/.206389493,6/.206389493,7/.220617,8/.220617,9/.228047,10/.228047,11/.233333}
\fill[sea] (\i,{7*\z}) circle (2pt);
\node[left,font=\footnotesize\sffamily] at (2,0){28};
\node[right,font=\footnotesize\sffamily] at (11.1,1.63){28.2333};
\node[right,font=\small\sffamily,text=grayblue] at (11.1,0){Site cap};
\end{tikzpicture}\par
{\small\color{grayblue}Eleven labels, $\tau=1$. The height is $K_r$. Lines join discrete values.}
\end{center}

{\small At $\tau=1$ the three-site value is the sharp CAT(0) bound. Among arbitrary metrics, exactly five sites are needed to beat it. See \S\S11--14 for the threshold and comparison.}
\pagehead{1}{All maximising distance tables}
In \S\S1--10 take $0<\tau<\theta_k$ when $r\ge3$. Write $b=\sqrt{K_r}$ and $g=y/x$. For a set $I$ of labels, $\cut_I$ is the distance equal to one across the cut and zero within either part. Intervals are clockwise and half open, with endpoints on the boundaries between labels. Start at any boundary $v_0$ and put $v_i=v_0+im\bmod n$.

\lead{Theorem 2.} At $r=2$ the only maximisers are consecutive blocks of sizes $m,m+1$ at any positive separation. At $r\ge3$ the following list is exhaustive up to positive scaling.
\[
 W_j=g\sum_{i=j}^{j+2k-1}\cut_{[v_i,v_{i+1})}+\cut_{[v_{j+2k},v_j)} .
\]
For an odd cap take $W_0$. At an even cap take $(1-t)W_0+tW_1$, $0\le t\le1$. Every interior mixture uses all $q+1$ sites. Call $q$ consecutive boundaries in jump order a window. The second window drops the first boundary and adds the next one.

\begin{center}
\begin{tikzpicture}[x=.83cm,y=.72cm]
\foreach \j/\name in {2/{$W_0$},1/{$W_1$},0/{Mixture}}{
\node[left,font=\small\sffamily] at (-.25,\j){\name};
\foreach \i in {0,...,10}{\node[font=\scriptsize\sffamily] at (\i+.5,\j){\pgfmathtruncatemacro{\lab}{mod(\i+5,11)}\lab};}}
\foreach \a/\b/\j in {0/4/2,6/10/2,0/4/1,5/9/1,0/4/0,6/9/0}{
\fill[sea,opacity=.14,rounded corners=2pt] (\a+.04,\j-.36) rectangle (\b-.04,\j+.36);}
\foreach \a/\j in {4/2,5/2,10/2,4/1,9/1,10/1,4/0,5/0,9/0,10/0}{
\draw[warm,rounded corners=2pt] (\a+.06,\j-.36) rectangle (\a+.94,\j+.36);}
\end{tikzpicture}
\end{center}
{\small\color{grayblue}For $n=11$, $k=2$, the boundaries in jump order are $0,5,10,4,9,3$. The two shaded blocks show repeated sites. The display starts at label 5.}

\lead{Attainment.} Each $W_j$ uses $q$ blocks, two of size $h+1$ and $2k-1$ singletons. This follows from $v_{2i}=v_0-i$ and $v_{2i+1}=v_0+m-i$. The $m$-intervals each contain one designated large block and $k-1$ singletons. The closing interval has $k$ singletons. Give each large block mass $(y+x)/(2b)$ and each singleton $2x/(2b)$. These add to one. On an $m$-interval $I$ the imbalance $1-2p(I)$ equals $x/b$, and on the closing interval it equals $y/b$.

A cut on $s$ consecutive labels contributes $c_s=s(n-s)-2\tau$ to $D-\tau S$ and $4p(I)(1-p(I))$ to $Q$. Thus each displayed cut gives equality at $b^2$. The law maximises $Q$ because this sum of concave cut quadratics is stationary. Indeed the weight times the imbalance is constant and the intervals cover each label $k$ times.

At an even cap the common refinement has successive sizes $h,1^k,h+1,1^k$ starting at $v_0$, where $1^k$ means $k$ singles. Give the two designated blocks respective masses $(y-x)/(2b),(y+x)/(2b)$ and the singles $2x/(2b)$. This projects to the previous law for both windows. All blocks are distinguished by the cuts, as their endpoints form a connected graph on the boundaries. Indeed, if two sites had the same cut memberships, the boundaries on the arc between them would have no cut edge to the other boundaries. On the boundaries of the positive cuts, connectivity also makes the maximising site law unique. The difference of two maximising laws must have sum zero on each positive cut by strict concavity in its mass. Its cumulative sums therefore coincide at all boundaries. This proves attainment for every mixture. For two sites a split of sizes $s,n-s$ with $2l$ changes has ratio $s(n-s)-2l\tau$, maximised exactly at $s=m$ or $m+1$ and $l=1$.
\pagehead{2}{A certificate on the block boundaries}
Group labels at each site into a single block, keeping first appearances and deleting other visits one by one, then repeating each retained site according to its count. This keeps $D,C$ fixed and can only shorten the tour by the triangle inequality. Write $a_i$ for the successive block sizes. The two-site case is immediate. For the remaining cases we use the parameters of the allowed cap even when fewer blocks occur. All intervals below are nonempty and proper.

\lead{Circle comparison.} Place the blocks on a circle with consecutive gaps $d_{i,i+1}$ in site order, of circumference $S$. The shorter-arc distance $\rho$ dominates $d$ and has the same side lengths. It is a sum of interval cuts. Indeed, integrate the cut of a moving semicircle against half the length measure. Two points at distance $z$ are separated for a set of starting positions of length $2z$. No gap exceeds half the circumference, so both sides are nonempty almost everywhere.

We seek site masses $p_i$ with $w_i=2b p_i$ such that
\begin{align}
 a_i a_j &\ge w_i w_j \qquad(i\ne j), \tag{1}\\
 w(I)(2b-w(I)) &\ge c_s\qquad\text{for every interval of $s$ labels formed by whole blocks.} \tag{2}
\end{align}
Then, writing $E=D-\tau S$, we get
\[
 E(d)-b^2Q_d(p)\ \le\ E(\rho)-b^2Q_\rho(p)\ \le\ 0 .
\]
In fact, the increase in $E-b^2 Q$ is exactly
\[
 \sum_{i<j}(a_i a_j-w_i w_j)(\rho_{ij}-d_{ij}) .
\]
This is nonnegative by (1). The second step integrates (2). We will also need to know which cuts can be tight, even if we drop (1).

\lead{Difference inequalities.} Set
\[
 f_j=\sqrt{j(j+1)+x^2},\quad \eps_j=j+\tfrac12-f_j,\quad
 H=\tfrac n2-b=2k\eps_0+\eps_h .
\]
Here $H,b>0$. The sequence $\eps_j$ is positive, strictly decreasing and strictly convex, as follows by differentiating its real extension. Also $\eps_1<\eps_0/3$ by rationalising, since $f_1>3x$.

Write $z_i=a_i-w_i$, with sum $2H$. By using both orientations of each interval, (2) becomes
\[
 z(I)\le e_s=s-b+\sqrt{b^2-c_s}
 =\begin{cases}H-\eps_{m-s}&s\le m,\\
 H-\eps_{s-m-1}+2(s-m)-1&s>m .
 \end{cases} \tag{3}
\]
For a boundary graph use an ordinary edge between each ordered pair of distinct boundaries, of cost $e_s$ for clockwise length $s$. For each block add a forward auxiliary edge of cost $a_i$ to enforce $z_i\le a_i$, even when a cut score is negative. To try for (1) include optional backward block edges of cost zero for $z_i\ge0$.

For each edge subtract $2H$ times its signed crossing number at a fixed origin. The adjusted cost bounds the change in a cumulative sum of $z$. Thus feasibility is equivalent to nonnegative cost on each simple cycle. Indeed shortest distances from one vertex give potentials, with the wrap correction restoring total $2H$. An edge can be made strict unless it lies on a zero cycle, by slightly lowering its cost. Averaging feasible potentials makes all such edges strict at once.

\pagehead{3}{Which cycles can obstruct the certificate?}
In a simple cycle let $l$ count ordinary interval edges only, $P$
be the total length of auxiliary edges, $a$ the total unsigned
length of backward edges, and $w$ the winding. Write
$J=\sum(s-m)_+$ over ordinary edges and
$j(s)=\min\{|s-m|,|s-m-1|\}$. The adjusted cost $B$ satisfies
\[
 \begin{aligned}
 B&=a+(2w-l)b+\sum f_{j(s)},\\
 B&\ge (l-2w)H-l\eps_0+J+P .
 \end{aligned}
\]
The identity follows from $\sum s+P-a=wn$ and
$e_s=s-b+f_{j(s)}$. The inequality follows from (3).
If $2w\ge l$, positivity follows from $l>0$ or $a>0$. If both vanish, the cycle is auxiliary-only and winds positively. If $l-2w\ge2$
use $l\eps_0\le(2k+2)\eps_0<2H$. If $l-2w=1$, then $l$ is odd.
For $l\le2k-1$ the bound is positive. For $l=2k+1$ it is still
positive if $J+P\ge1$, since $H-l\eps_0=\eps_h-\eps_0>-1$.
Thus only $l=2k+1$, $w=k$, $J=P=0$ remains, with at most one
backward edge. Write $a=0$ if that edge is absent. Write $j_i=m-s_i$ on ordinary edges. Then
\[
 \sum j_i=h-a,\qquad \text{cost}=H-\sum\eps_{j_i}.
\]

\lead{Forward edges alone.} For $a=0$, convexity gives $\sum\eps_{j_i}\le2k\eps_0+\eps_h=H$, with equality only when all the deficit is placed on one edge. Indeed moving a unit from the smaller of two positive entries to the larger strictly increases the sum. The zero cycles are precisely $2k$ jumps of length $m$ and one of length $k$. When $h=0$ all jumps coincide in length. All auxiliary inequalities may be made strict, giving positive masses. This proves feasibility of (2) alone with a law tight only on cuts of windows $W_j$ whose boundaries are present.

\lead{With a backward edge.} For $a>0$, two positive deficits would give
\[
 \sum\eps_{j_i}\le(2k-1)\eps_0+2\eps_1<2k\eps_0 .
\]
So a nonpositive cycle must be a path of $2k+1$ forward steps, each of length $m$ except possibly one of length $m-l_0$, closed by a backward step of length $a=h-l_0>0$. Its cost $\eps_h-\eps_{l_0}$ is strictly negative. This requires all $2k+2$ sites. In the absence of such a path, (3) allows $z_i>0$ simultaneously, which gives strict (1).

\lead{Why the exception matters.} With seven labels and four sites, the path $1\to4\to0\to2$ followed by the backward step to $1$ has lengths $3,3,2,-1$. No law can satisfy (2) and $w_i\le a_i$ at every block here. We only need the pairwise products in (1). The next page constructs them directly.

\begin{center}
\begin{tikzpicture}[x=1.22cm,y=.95cm,>=stealth]
\draw[grayblue!35] (0,0)--(7,0);
\foreach \j in {0,...,7}{
 \draw[grayblue] (\j,-.07)--(\j,.07);
 \node[below,font=\small\sffamily,text=grayblue] at (\j,-.13) {\pgfmathtruncatemacro{\lab}{mod(\j+1,7)}\lab};
}
\foreach \j in {0,3,6,7} \fill[sea] (\j,0) circle (2pt);
\fill[warm] (8,0) circle (2pt);
\node[below,font=\small\sffamily,text=warm] at (8,-.13){2};
\foreach \a/\b/\d in {0/3/3,3/6/3,6/8/2}{
 \draw[sea,thick,->] (\a,.06) to[out=55,in=125] node[above,font=\small\sffamily] {$+\d$} (\b,.06);
}
\draw[warm,thick,->] (8,-.49) to[out=-115,in=-65] node[below,font=\small] {$-1$} (7,-.49);
\end{tikzpicture}\par
{\small\color{grayblue}Boundary 1 appears twice because the walk winds once around the labels.}
\end{center}
For this example $k=1,h=2$. The three forward costs, less the wrap correction, sum to
$3H-2\eps_0-\eps_1-2H=\eps_2-\eps_1<0$.
The backward edge would cost zero. The repair allows $w_A>1$ on the single label $A=[1,2)$. Reductions on the other blocks keep all pairwise products within (1).

\pagehead{4}{The exceptional path}
Write its boundaries in path order as $u_0,\ldots,u_{2k+1}$, and write $l=l_0$. Set $j_i=m-s_i$ on the step from $u_i$ to $u_{i+1}$, and $d_i=\eps_{j_i}$. Thus at most one $j_i$ is nonzero. Prescribe $z$ to have sum $H-d_i$ along each step, with total $2H$ around the circle. This determines cumulative sums since the path visits every boundary once.

\lead{All intervals.} For a subpath of $2t+1$ steps, let $J'$ be the sum of its deficits. Modulo full turns the interval length is $m-t-J'$ and the $z$ sum is $H-\sum d_i$ on this subpath. This is at most $H-\eps_{t+J'}$. For $2t$ steps take the complementary interval instead. Its length is $t+J'$ and its $z$ sum is $\sum d_i$. We need
\[
 \sum d_i+\eps_{m-t-J'}\le H .
\]
For $t<k$ the left side is at most $(2k-1)\eps_0$. For $t=k$ and $J'=0$ the left side is $2k\eps_0+\eps_h=H$.
For $t=k$ and $J'>0$ use
$\eps_l+\eps_{h-l}\le\eps_0+\eps_h$ by convexity.
Both lengths lie in $[1,m]$ since $J'\le l<h$ and $t\ge1$ in the even case. To check the other orientation, put $R=\sum f_{j_i}$ on the subpath.
The short interval has $w$-mass $b-R$ in the odd case and $R$
in the even case. In both cases $0<R\le 2kx+f_l<b$ since $l<h$.
Thus the short mass lies strictly between $0$ and $b$.
Its upper bound $b+\sqrt{b^2-c_s}$ is strict, which is precisely
the complementary inequality in (3).

\lead{The product test.} Put $A=[u_0,u_{2k+1})$, $B=[u_1,u_{2k})$. The two-step displacements are $-1-j_i-j_{i+1}$ modulo $n$. The cyclic order starts at $u_0$, then visits the odd indices in descending order, then the positive even indices in descending order. Indeed the two separating lengths $|A|,|B|$ below are positive and together with the two-step lengths add to exactly $n$. The block data are
\[
\begin{array}{lll}
\toprule
\text{Block}&\text{Size}&z\\ \midrule
 A & h-l & -(\eps_l-\eps_h)\\
 B & h-l+1+j_0+j_{2k} & H-\sum_{i=1}^{2k-1}d_i\\
 {}[u_{i+2},u_i),\quad 0\le i<2k &1+j_i+j_{i+1}&d_i+d_{i+1}\\ \bottomrule
\end{array}
\]
For example the $B$ row sums the interior $2k-1$ steps, removing $k-1$ full turns. The last row is the complement of two successive steps. Each block has size at most $h+1\le m$, so the short-interval test gives $w_i>0$. Outside $A$ we have $z_i\ge\eps_0+\eps_h>0$, giving strict (1) for pairs avoiding $A$. Convexity bounds the secant slope $(\eps_l-\eps_h)/(h-l)$ by $(\eps_0-\eps_h)/h$, strictly for $l>0$. Consequently
\[
 \frac{w_A}{a_A}\le \frac{y-x}{h},\qquad
 \frac{w_i}{a_i}\le\frac{y+x}{h+1}\quad (i\ne A).
\]
Their product bound is exactly one since $y^2-x^2=h(h+1)$. The only possible equality in (1) is $A,B$ with $l=0$. This completes the upper bound.
\pagehead{5}{Why the mixtures exhaust equality}
We first work in grouped order with positive distances between distinct sites. If equality holds, the comparison on page 3 gives $d=\rho$ except possibly on $A,B$ in the exceptional path with $l=0$. In that case write $d_{AB}=\rho_{AB}-\Delta$, $\Delta\ge0$. The comparison also gives $E(\rho)=b^2 Q_\rho(p)$. We must still identify which cuts occur, since the law used for $d$ need not maximise the mean on $\rho$.

\lead{Support of the cuts.} If $d=\rho$, use a law from the forward inequalities alone, strict off their zero cycles. Equality forces every positive cut into a complete window. If $\Delta>0$, use the exceptional law. A short odd subpath of $2t+1$ steps then gives equality only at $t=0$ since $(2t+1)\eps_0>\eps_t$ for $t>0$. A short interval from an even subpath gives equality only at $t=k$. Thus here too all cuts belong to the two windows. Long orientations are strict in (3).

Each boundary between distinct sites occurs in some positive cut, since the adjacent gap is a sum of weights of cuts ending there. In the cyclic order of jumps by $m$ a window is a string of $q$ successive boundaries. With at most $q+1$ available, one has either a single window or two consecutive windows. Indeed two distinct strings sharing at least $q-1$ positions must be adjacent since $n\ge q+2$ when $q<n$. For $q=n$ all windows give the same cuts.

\lead{One window.} Write the cut representation with unknown weights. The law of page 2 is tight cut by cut, hence maximises $Q_d$. At an interior maximum all site derivatives coincide. Across a boundary the change in the derivative divided by four is the outgoing weight times imbalance minus its incoming counterpart. Thus the weighted imbalances agree around the window, giving precisely a multiple of $W_0$.

\lead{Two windows.} Write $I_i=[v_i,v_{i+1})$, $0\le i\le2k$, and $J_j=[v_{j+2k},v_j)$, $j=0,1$. Put $A=[v_0,v_{2k+1})$, $B=[v_1,v_{2k})$, and let $e_{AB}$ be one on the pair $A,B$ and zero elsewhere. We have $I_0=A\cup J_1$ and $I_{2k}=A\cup J_0$. On the four groups $A,B,J_0,J_1$ this gives
\[
 2e_{AB}=\delta_{I_0}+\delta_{I_{2k}}-\delta_{J_0}-\delta_{J_1}.
\]
Subtracting $\Delta e_{AB}$ adds $\Delta/2$ to each closing weight and subtracts $\Delta/2$ from each end weight. Write $L,R\ge0$ for the adjusted closing weights and $a_0,\ldots,a_{2k}$ for the adjusted path weights. Allow signed $a_i$ for now.

All cuts are tight at the common law on page 2. Equality gives $E=b^2Q_d(p)=b^2C(d)$, so stationarity holds even in this signed representation. The path and closing imbalances are $x/b$ and $y/b$. Conservation at the two ends and along the common path gives
\[
 xa_0=yL,\qquad xa_{2k}=yR,\qquad xa_i=y(L+R)\quad(1\le i<2k).
\]
Thus all coefficients are nonnegative and the table is $LW_0+RW_1$. A positive shortening forces both closing weights to be positive. If one weight is zero the result uses just $q$ sites.

For an interior mixture the positive side gaps recover the $q+1<n$
consecutive boundaries in jump order and hence their unique first
boundary $v_0$. Let $Y$ be the first singleton of $J_1$ and $X$
the last of $J_0$ in clockwise order. The cuts give
$d(A,Y)=(g+1)R$ and $d(A,X)=(g+1)L$. Thus
$t=d(A,Y)/(d(A,Y)+d(A,X))$ is unique for fixed labels.
A pure window can be the endpoint of either adjacent segment.

\pagehead{6}{The original order and the Ptolemy defect}
\lead{Returning to the original order.} Use one vertex per boundary of the actual grouped sites and one edge per positive cut, joining its two endpoints. For one window this graph is a cycle. For an interior mixture it is the union of two cycles sharing $q-1\ge2$ vertices. Deleting any one vertex leaves the graph connected.

Let $U,V$ be neighbouring sites and $Z$ a third site. Delete the boundary between $U,V$. The remaining boundaries split into two nonempty sets on the arcs from $V$ to $Z$ and from $Z$ to $U$. Some surviving edge joins these sets. Its cut separates $Z$ from both $U,V$, so it contributes twice its positive weight to
\[
 d(U,Z)+d(Z,V)-d(U,V).
\]
Every other cut contributes a nonnegative amount. Thus inserting a third site costs strictly more. If a site occurs in separate runs, consider the last deletion of a visit different from both neighbours during regrouping. It must preserve length. If the neighbours coincide this is a positive detour, and otherwise the strict inequality rules it out. Later deletions of adjacent duplicates preserve the cyclic run order.

This completes Theorem 2. \hfill$\square$

\lead{How far from Ptolemy?} For an ordered quadruple $P,U,Z,V$ let
\[
 F(d)=d_{PZ}d_{UV}-d_{PU}d_{ZV}-d_{PV}d_{UZ},\qquad
 \Pi(d)=\frac{\max_{P,U,Z,V} F(d)}{\operatorname{diam}(d)^2}.
\]
Repeated sites are allowed. Thus $\Pi(d)=0$ precisely when Ptolemy's inequality holds.

\lead{Theorem 3.} For $r\ge3$, put $c=x/y=1/g$. On the maximising family of Theorem 2, with $t=0$ at an odd cap, we have
\[
 \boxed{\qquad \Pi\big((1-t)W_0+tW_1\big)=
 \frac{k-1}{2k}+\frac{t(1-t)(1-c^2)}{2k^2}.\qquad}
\]
At cap four $k=1$ and $c<1$, so only the three-site endpoints satisfy Ptolemy. For $r\ge5$ every maximiser has $\Pi\ge1/4$, with equality at a pure five-site maximiser. Consequently imposing Ptolemy strictly lowers the maximum from five sites onwards. Indeed the set of label pseudometrics with $C=1$ and at most $r$ sites is compact, since every distance is at most one and all conditions are closed. Ptolemy's inequality is closed as well.

\lead{Coordinates.} Write $U=W_0/g$ and $V=W_1/g$. Starting from $A$, the order is $Y_1,\ldots,Y_k$, then $B$, then $X_1,\ldots,X_k$. These two runs correspond to $J_1$ and $J_0$ respectively. For $U$ the coordinates on a circle of circumference $N=4k+2c$ are
\[
 A=Y_1=0,\qquad Y_i=2i-2,\qquad B=2k,\qquad X_j=2k+2j-1+c .
\]
Indeed, relative to $A$, the last $2i-2$ of the $2k$ unit cut indicators flip at $Y_i$, all flip at $B$, and the last $2j-1$ flip back at $X_j$. This follows by listing the boundaries $v_{2s}=v_0-s$, $v_{2s+1}=v_0+m-s$. The closing cut of weight $c$ picks out the $X$ sites. Counting differences gives the shorter-arc distances. Reflection interchanges $Y_i$ with $X_{k+1-i}$ and fixes $A,B$, taking $U$ to $V$. When $h=0$ only $U$ is needed and we can duplicate $Y_1$ as $A$.

\pagehead{7}{Computing the largest four-point excess}
In these scaled units the diameter of either table and every mixture is $2k$, attained at $A,B$. Pairs crossing the closing cut differ in at most $2k-1$ unit cuts. Other pairs differ in at most $2k$.

\lead{Endpoint bound.} Repeated points give $F\le0$ directly. For four distinct points on a circle with a gap at least $N/2$, all four lie on a closed semicircle, hence have line distances and satisfy Ptolemy. Otherwise write the cyclic gaps as $a,b,e,f$, choosing $a$ to be the common gap of two shortest diagonal arcs. Each diagonal uses two successive gaps, and these arcs share exactly one. The diagonals have lengths $a+b,a+f$. Either side product is at most the diagonal product since $e\le a+b+f$. It suffices to test the diagonals as positive product, giving
\[
 (a+b)(a+f)-ae-bf=a(N-2e).
\]
For any fixed cyclic quadruple in $U$, this excess is affine in $c$. Every distance has slope given by the closing cut, and the quadratic coefficient vanishes. In a two-against-two split the cut is consecutive, so the positive product cancels one negative product. All other splits contribute zero. Check $c=0,1$ for this fixed diagonal pairing. At either endpoint choose the shortest arcs afresh, using the line case if a gap reaches half the circumference.

At $c=1$ all gaps are even integers and $N=4k+2$. Both diagonals are at most $2k$, giving $N+a-e\le4k$, hence $e\ge a+2$. At $c=0$ all gaps are integral and $N=4k$. The only antipodal pair of distinct locations is $A,B$, since the $Y$ coordinates are even in $[0,2k)$ and the $X$ coordinates odd in $(2k,4k)$. Thus the diagonal sum is at most $4k-1$, so $e\ge a+1$. In either case
\[
 F(U)\le2a(2k-1-a)\le 2k(k-1)
\]
on this grid, since $(a-k)(a-k+1)\ge0$ for integers. Interpolation and reflection give the same bound for both endpoints at the required $c$.

\lead{Mixtures.} For $H=U-V$ the only possibly nonzero entries, up to symmetry, are
\[
 H_{AX_j}=1+c,\quad H_{AY_i}=-(1+c),\quad
 H_{BX_j}=-(1-c),\quad H_{BY_i}=1-c .
\]
For four distinct indices at most two products in $F(H)$ can be nonzero. Each has magnitude $1-c^2$, since a contributing pairing must use both $A$ and $B$. Therefore
\[
 F((1-t)U+tV)=(1-t)F(U)+tF(V)-t(1-t)F(H)
 \le 2k(k-1)+2t(1-t)(1-c^2).
\]

\lead{Attainment.} Take $A,Y_i,B,X_j$ with $i=\lfloor k/2\rfloor+1$, $j=k+1-i$. Reflection preserves the diagonal pairing. In $U$ the diagonals have lengths $2k,2k-1+c$. The gaps are $(k,k,k-1+c,k+1+c)$ for even $k$ and $(k-1,k+1,k+c,k+c)$ for odd $k$. Substitution gives $F(U)=F(V)=2k(k-1)$ and $F(H)=-2(1-c^2)$. This also covers $k=1$ with the collapsed pair at each endpoint. Divide by $4k^2$ to obtain Theorem 3. \hfill$\square$

\pagehead{8}{What changes at the fourth site?}
At $r=4$ and $\tau=1$ the parameters simplify to $k=1$ and $c=1/(2m+1)$. The four blocks $A,Y_1,B,X_1$ have sizes $m-1,1,m,1$. At one end of the segment $A$ merges with $Y_1$, and at the other it merges with $X_1$. All mixtures give the same objective as the three-site configuration. Theorem 3 measures the change in their four-point geometry.
\[
 \Pi((1-t)W_0+tW_1)=\frac12\big(1-(2m+1)^{-2}\big)t(1-t).
\]
For seven labels the equal mixture gives $\Pi=6/49$. Thus the Ptolemaic constraint keeps the value of the four-site problem while deleting the interior of every maximising segment.

\begin{center}
\begin{tikzpicture}[x=9.2cm,y=22cm]
\foreach \height in {0,.122449,.25,.28}{
 \draw[mist] (0,\height)--(1,\height);
}
\foreach \v/\lab in {0/0,.5/{1/2},1/1}{
 \draw[mist] (\v,0)--(\v,.283);
 \node[below,font=\small] at (\v,-.003){$\lab$};
}
\node[left,font=\small] at (0,0){$0$};
\node[left,font=\small] at (0,.122449){$6/49$};
\node[left,font=\small] at (0,.25){$1/4$};
\draw[sea,very thick,domain=0:1,samples=81] plot (\x,{24/49*\x*(1-\x)});
\draw[warm,very thick,dashed,domain=0:1,samples=81] plot (\x,{.25+(1-(1-sqrt(6)/3)/(3-sqrt(6)/3))/8*\x*(1-\x)});
\foreach \v in {0,1}{
 \fill[sea] (\v,0) circle (2pt);
 \fill[warm] (\v,.25) circle (2pt);
}
\fill[sea] (.5,.122449) circle (2pt);
\node[above,font=\small\sffamily,text=sea] at (.5,.129){Four sites};
\node[above,font=\small\sffamily,text=warm] at (.5,.283){Six sites};
\node[below,font=\small\sffamily,text=grayblue] at (.5,-.026){Mixture weight $t$};
\node[above,font=\small,text=grayblue] at (0,.292){$\Pi$};
\end{tikzpicture}\par
{\small\color{grayblue}Seven labels, $\tau=1$. At six sites even the endpoints violate Ptolemy.}
\end{center}
\lead{A distortion consequence of Theorem 3.} Suppose a maximiser $d$ for $q\ge5$ admits a Ptolemaic table $\rho$ with $d\le\rho\le\Lambda d$ after rescaling. On the attaining quadruple let $P$ be the diagonal product and $R$ the sum of the other two products in $d$. By Ptolemy in $\rho$,
\[
 P\le\Lambda^2R,\qquad
 R=P-\Pi(d)\operatorname{diam}(d)^2\le P(1-\Pi(d)).
\]
The witness has the same two diagonal lengths at both endpoints. In scaled units $P=2k(2k-1+c)$, so
\[
 \Lambda\ge\left(1-\frac{2k}{2k-1+c}\Pi(d)\right)^{-1/2}
 \ge (1-\Pi(d))^{-1/2}\ge\sqrt{2k/(k+1)} .
\]
The estimate uses one quadruple and need not be sharp. The exact constrained maximum is a different problem. For $\tau=1$ and $5\le n\le15$, Tomar's Theorems 8.6 and 8.12 bound it by $K_3$ even without a site cap. The triangle attains that bound for every $r\ge3$ in this range.

\pagehead{9}{Stability at a fixed size}
Fix $m,r,\tau$. For a label table on at most $r$ sites with $S=1$, put $G(d)=K_r C(d)-E(d)$. Let $\mathcal M$ be the set of normalised maximising label tables. Distances between tables use the entrywise maximum norm, with the label order fixed.

\lead{Theorem 4.} For $r\ge3$ and $0<\tau<\theta_k$ there is a finite $A_{m,r,\tau}$ such that every such table satisfies
\[
 \operatorname{dist}_\infty(d,\mathcal M)\le A_{m,r,\tau}\sqrt{G(d)} .
\]
The exponent $1/2$ cannot be increased. The constant may depend on all three parameters.

\lead{Proof.} Fix a partition of the labels into at most $r$ groups, retaining the original list order. Allow different groups to have distance zero. The metric inequalities and $S=1$ define a compact polytope since every distance is at most $1/2$. Ignore the empty one-group case. Choose one strictly positive certificate $p$ for the grouped order, independently of $d$. Use strict pair products when available and the law on page 5 for the exceptional path. For two groups use equal masses. Keep the formal groups, first-appearance order and law even on faces where groups merge. The grouped tour stays nonconstant since $S=1$. Define
\[
 F(d)=K_r Q_d(p)-E(d),\qquad
 V_i(d)=\partial_i Q_d(p)-\partial_1 Q_d(p).
\]
These are linear in $d$. Grouping and comparison give $0\le F\le G$. Put $\eta=\min_i p_i$ and test $p+t(e_i-e_1)$ in $C$ for $|t|\le\eta$. Its gain is $t V_i-4d_{i1}t^2$. Since $|V_i|\le2$, taking $t=\eta V_i/4$ gives $C-Q_d(p)\ge\eta V_i^2/8$. As $K_r>0$ and $K_r(C-Q_d(p))=G-F\le G$, each $V_i=O(\sqrt G)$.

\lead{The zero set.} Thus every maximiser satisfies $F=0$, $V_i=0$. Conversely, $F=0$ forces equality throughout the comparison, including grouping since $\tau>0$. If $d=\rho$, the table is a sum of cuts, so $V=0$ suffices by concavity. Otherwise only the exceptional pair with $l=0$ can differ. The tight intervals for this certificate restrict the positive cuts to the two windows. A zero gap cannot be an endpoint of a positive semicircle cut. Retain all formal boundaries and give missing cuts zero weight. Here $w_A=y-x$, $w_B=y+x$ and all other $w_i=2x$, exactly the common law. The signed calculation on page 6 uses just the cut support and stationarity. It gives a nonnegative mixture, so $p$ again maximises $Q_d$. The two-group case follows directly.

\lead{Distance to the zero set.} Subdivide by the signs of $V_i$. On each cell $F+\sum_i|V_i|$ is affine and nonnegative. In a cell with both zero and positive vertex values, any convex representation puts at most the function value divided by the smallest positive vertex value on the positive vertices. Move that weight to a zero vertex. This bounds distance by a constant times the function. On a cell with positive minimum compare to any global maximiser using the diameter of the normalised space. Identically zero cells need no bound. Finiteness of the cells and partitions and boundedness of $G$ now give the square-root estimate.

\pagehead{10}{Why the exponent is sharp}
\lead{Exact loss on a window.} Give the $2k+1$ cuts of a single window arbitrary positive weights $w_j$. Number its blocks in cyclic order. Each cut isolates $k$ successive blocks, one cut starting at each $j$. Write $s_j=1-2p([j,j+k))$ for its imbalance in block indices. Then $\sum s_j=1$. Conversely any nonnegative $s_j$ of sum one is realised by
\[
 p_{j-1}=(s_j+s_{j+k})/2.
\]
Indeed summing these masses from $j$ to $j+k-1$ uses all imbalances except $s_j$ once. Thus for the weighted table $d$,
\[
 C(d)=\sum_j w_j-\min_p\sum_j w_j s_j^2
     =\sum_j w_j-\left(\sum_j w_j^{-1}\right)^{-1}.
\]
Cauchy--Schwarz gives the bound, attained with $s_j$ proportional to $1/w_j$.

\lead{Sharpness.} Write $W$ for the original window, $S_0=S(W)$ and $I$ for one of its $m$-cuts of weight $g$. Put $d_t=(W+t\delta_I)/(S_0+2t)$ for $t>0$. At the original law $p_0$ each cut is tight, so $E(d_t)=b^2Q_{d_t}(p_0)$. The reciprocal sum changes from $b/y$ to $b/y-t/[g(g+t)]$. Subtracting $Q_{d_t}(p_0)$ from the formula above, using $s_I=x/b$, gives
\[
  G(d_t)=\frac{t^2 x^2(1-x/b)}{(S_0+2t)\big(g+t(1-x/b)\big)} .
\]
Any maximiser $d'$ sufficiently close to $d_0$ has a partition refining that of $d_0$, since distinct sites of $d_0$ have a positive minimum separation. The certificate for this finer partition maximises both tables, since both attain equality. It projects to $p_0$ by uniqueness on $W$. For groups $i$ inside $I$ and $j$ outside, the derivative difference $\partial_i Q-\partial_j Q$ at this fixed law vanishes on $d'$ and equals $4tx/[b(S_0+2t)]$ on $d_t$. It is $8$-Lipschitz in the entrywise maximum norm. Hence for small $t$,
\[
 \operatorname{dist}_\infty(d_t,\mathcal M)\ge \frac{tx}{2b(S_0+2t)}.
\]
More distant maximisers satisfy this automatically as $d_t\to d_0$. Thus every exponent above $1/2$ fails, even allowing the extra site at an even cap.
\hfill$\square$

With $S=1$, the largest side is at least $1/n$ and every distance is at most $1/2$. Thus $1/n\le C\le1$ and the ratio deficit $K_r-E/C$ gives the same exponent.

\pagehead{11}{The transition to two-site optimality}
Write $T(\tau)=m(m+1)-2\tau$, $E_\tau=D-\tau S$ and $\theta=\theta_k$ for a fixed cap $r\ge3$. We now allow every positive penalty.

\lead{Theorem 5.} For $\tau\ge\theta$ the maximum is $T(\tau)$. The maximisers within the cap are exactly the nonzero nonnegative sums of consecutive $m$-cuts, with at least one of the $n$ cuts absent if $\tau>m(m+1)/2$. A single such cut always suffices.

\lead{Proof.} Put $M=m(m+1)/2$, $\Delta=MS-D$ and $B=S-2C$.
Both $\Delta$ and $B$ are nonnegative. Indeed the original circle
lift dominates $d$ and is an integral of interval cuts with total
weight $S/2$. Each cut contributes at most $2M$ to $D$ and at
most one to any $Q(p)$. Equality $\Delta=0$ holds exactly for
nonnegative sums of $m$-interval cuts. Equality forces $d=\rho$
entrywise and every positive cut to have shorter size $m$.
The converse follows by addition.

Write $T(\tau)=2(M-\tau)$ and $E_\tau=D-\tau S$.
At $\theta=\theta_k$, take $\tau\uparrow\theta$ in the window bound.
Since $2kx+y=b$, we have $4k^2x^2\le T(\tau)-h(h+1)$.
The root tends to zero, so $E_\theta\le T(\theta)C$.
A single $m$-cut attains equality. For $\tau\ge\theta$,
\[
 T(\tau)C-E_\tau
 =\Delta-(M-\tau)B
 =T(\theta)C-E_\theta+(\tau-\theta)B\ge0.
\]
If $\theta<M$ and equality holds at $\theta$, test that same table
at $\theta-u$ for small $u>0$. We obtain $uB\le x^2 C$.
Here $c_k=2u$ and $F=h(h+1)+u$, hence $x^2=O(u^2)$ and $B=0$.
Thus $\Delta=0$ too. If $\theta=M$, equality at $\theta$ is just
$\Delta=0$. Strictly above $\theta$, equality requires both
$\Delta=B=0$.

For $d=\sum_j w_j\delta_{I_j}$, $I_j=[j,j+m)$, put $W=\sum_j w_j=S/2$. The pair $j-1,j+m$ is separated by all cuts except $I_j$, so $w_j=W-d_{j-1,j+m}$. If a coefficient vanishes, half mass on the corresponding pair gives $B=0$. Otherwise page 11 with $k=m$ gives $B=2/(\sum_j w_j^{-1})>0$.

Finally the site count is the number of
distinct incident boundaries of the positive cuts. A shorter
path between labels crosses at most $m$ successive boundaries,
so it cannot cross both endpoints of any one cut. Its distance
is zero exactly when it crosses no incident boundary.
Thus missing a cut is automatic for $r<n$. \hfill$\square$

\lead{What changes.} At $\tau=\theta$ the extra term $x^2$ disappears. If $h>0$, the closing cut has score zero, and a maximising window rescaled to give each path cut unit weight loses the closing cut in the limit. If $h=0$, then $\theta=M$ and the equally weighted window persists at the threshold, but ceases to maximise strictly above it. There is a strict drop on imposing Ptolemy exactly when $r\ge5$ and $0<\tau<\theta$.

\pagehead{12}{The sharp exponent at the transition}
\lead{Theorem 6.} For $r\ge3$ and $\tau\ge\theta$ the best stability exponent in Theorem 4 is $1/2$ at $\tau=\theta<M$ and $1$ everywhere else.

\lead{Proof.} Keep $S=1$ and write $G_\tau=T(\tau)C-E_\tau$ in this range. For the maximisers at penalty $\tau$ we claim
\[
 \operatorname{dist}_\infty(d,\mathcal M_\tau)
 \le \Delta+\mathbf1_{\{\tau>M,\ r=n\}}\, nB/2
 \qquad(\tau\ge\theta).
\]
Put $L=\sum_{i<j}(\rho_{ij}-d_{ij})$. Discard all non-\(m\) cuts, of weight \(U\le(\Delta-L)/2\), since $2M-s(n-s)\ge2$ on them. Then discard every \(m\)-cut separating an original zero pair. Their additional weight \(V\) is at most \(\sum_{d_{ij}=0,\ i<j}\rho_{ij}\le L\). Survivors cannot increase the site count. If \(\tau>M\) and all \(n\) cuts survive, also discard the lightest, of weight \(a\). At a maximising law for \(d\),
\[
 B\ge S-2Q_\rho(p)\ge 2a\sum_j(1-2p(I_j))^2\ge 2a/n
\]
since the imbalances sum to one. Otherwise take \(a=0\). Move all discarded weight to one survivor. The new sum satisfies Theorem 5. The change from \(\rho\) is at most \(U+V+a\) in any entry. Original zero pairs stay zero. For a nonzero pair \(\rho_{ij}-d_{ij}+V\le L\), so the error from \(d\) is at most \(U+L+a\le\Delta+a\). If none survive, \(1/2=U+V+a\le\Delta+a\) and any normalised single \(m\)-cut suffices.

\lead{At $\theta<M$.} The window bound at $\theta-u$ gives
\[
 G_\theta\ge uB-x^2 C,\qquad
 x^2\le\frac{u^2}{4k^2 h(h+1)} .
\]
Indeed $2u=4k^2x^2+4kxy$. For $B>0$ take $u=B\le1<\theta$. Since $C\le1/2$ and $h\ge1$, we get $G_\theta\ge15B^2/16$. Thus $\Delta=G_\theta+(M-\theta)B=O(\sqrt{G_\theta})$ and the distance bound applies.

For sharpness give the $2k$ path cuts of a window weight one and the closing cut weight $t>0$, then divide by $4k+2t$. By the reciprocal formula on page 11 the mean before normalisation is $2k+t-t/(1+2kt)$. The numerator before normalisation is $2kT(\theta)$. Consequently
\[
 G_\theta=\frac{2kT(\theta)t^2}{(1+2kt)(4k+2t)},\qquad
 \Delta=\frac{h(h+1)t}{4k+2t}.
\]
Since $\Delta$ is linear and vanishes on all maximisers, distance is bounded below by a positive constant times $t$ as $t\downarrow0$.

\lead{Linear regimes.} For $\theta<\tau<M$, the inequality $G_\theta\ge0$ gives $G_\tau\ge(\tau-\theta)\Delta/(M-\theta)$. At $\tau=M$, $G_\tau=\Delta$. For $\tau>M$, $G_\tau=\Delta+(\tau-M)B$ controls both terms in the distance bound.

For sharpness add $t\delta_{[0,1)}$ to $\delta_{[0,m)}$ and divide by $2+2t$. This uses three sites, has $\Delta=m(m-1)t/(2+2t)$ and has gap exactly $\Delta>0$, since equal masses at $0,m$ balance both cuts and give $B=0$. All maximisers have $\Delta=0$. \hfill$\square$

\pagehead{13}{Exact Ptolemaic distortion on five sites}
The largest additive violation need not determine the smallest distortion. We compute the latter for five-site windows, including the endpoints of the six-site family. We use the scaled distances on page 7, writing $x$ for a site in this section only.

\lead{Proposition 7.} For a pure \(k=2,\ h>0\) window put \(p=3+c,\ s=1+c\). In order \(a=A=Y_1,y=Y_2,b=B,x=X_1,z=X_2\) the sides are \(2,2,s,2,s\), and
\[
 d_{ab}=4,\qquad d_{yx}=d_{yz}=d_{ax}=d_{bz}=p.
\]
The bound from the witness is \(\sqrt{p/(p-1)}\). The least distortion into a Ptolemaic table is the positive root \(L\) of
\[
 2L^3+spL^2=p^2.
\]
For instance \(m=3,\tau=9/5,r=5\) gives \(x_{\rm root}^2=2/15,\ c=1/4\). The witness gives \(\sqrt{13}/3=1.20185\ldots\), whereas \(32L^3+65L^2=169\) gives \(L=1.26565\ldots\).

\lead{Lower bound.} Take \(d\le\rho\le\Lambda d\), \(u=\rho_{ax}, v=\rho_{yx}\). Ptolemy on \(a,y,b,x\) and \(a,y,x,z\) gives
\[
 4v\le2\Lambda(s\Lambda+u),\qquad pu\le4\Lambda^2+s\Lambda v .
\]
Eliminating \(u\) gives \((2p-s\Lambda^2)v\le ps\Lambda^2+4\Lambda^3\). Use \(v\ge p\) if the coefficient is positive. Otherwise the desired cubic inequality holds already.

\lead{An attaining table.} Scale just the five sides by \(L\), keep \(4,p,p\) on \(ab,yx,yz\), and set
\[
 \rho_{ax}=\rho_{bz}=u=2p/L-sL=sL+4L^2/p .
\]

Here \(3<p<10/3\) since \(c<1/(2h+1)\). Substitution at \(5/4,13/10\) brackets \(L\) strictly between them throughout this interval. At either test value the cubic minus its right side increases with $p$, so check $p=10/3$ at $5/4$ and $p=3$ at $13/10$. Thus \(L^2>p/(p-1)\) and \(s/p\le2/5\) give \(p\le u\le pL\) directly. Also \(u<4\) by evaluating its upper bound at \(p=10/3,L=5/4\). Every triangle with two sides has sum of those sides at least the corresponding diagonal, using \(4L\ge4\) or \((2+s)L=pL\). With two diagonals the shorter diagonal plus any side exceeds four. All five cyclic Ptolemy inequalities hold with equality by
\[
 4p=2L(u+sL),\qquad pu=4L^2+sLp,\qquad u^2=8L+s^2L^2
\]
and reflection. The two alternative pairings then obey the inequalities automatically. Thus the one-quadruple bound on page 9 is strictly weaker. \hfill$\square$

\pagehead{14}{The original objective and verification}
For $\tau=1$ the first jump and the final value simplify to
\[
 K_3=K_4=\frac{(m-1)(2m+3)^2}{4(m+1)},\qquad
 K_n=\frac{(2m+1)^2(m-1)(m+2)}{4m(m+1)} .
\]
The first is the sharp CAT(0) value for this ratio. Thus exactly five sites are needed to exceed it in an arbitrary metric. The last exceeds the first by $(m-1)/(2m(m+1))$. These endpoint values are already in Tomar's work on the three-class and metric problems.

\lead{Seven labels.} With $m=3$, the first intermediate pair of caps has $k=2$, $h=1$ and $T=10$. The root equation gives $3(x^2)^2-6x^2+1=0$. Thus
\[
\begin{array}{lrrrr}
\toprule
 r&2&3,\ 4&5,\ 6&7\\ \midrule
 K_r&10&81/8&11-\sqrt{6}/3&245/24\\
 &10.00000&10.12500&10.18350&10.20833\\
\bottomrule
\end{array}
\]
At six sites take boundaries in jump order $0,3,6,2,5,1$. The five-site windows omit $1$ and $0$ respectively. Their common refinement has sizes $1,1,1,2,1,1$. The equal mixture gives the average of their distance tables, with a common maximising law. A continuum of six-site tables therefore attains the five-site maximum.

\lead{Formal scope.} For $0<\tau\le m/2$ the Lean 4 supplement verifies the maximum at caps $2,3,n$, attainment by the displayed family at every cap, and its exact Ptolemy defect. The two-site calculation holds for all $\tau>0$. The intermediate upper bounds, full classification, global stability, transition and cubic distortion formula use written proofs. The verification report details the scope of the 192 checked declarations.

\lead{Numerical checks.} At $\tau=1$ the scripts check 21,780 boundary sets through 15 labels, 1,328 metric linear programmes through 11 labels and the equality systems on those same partitions. A further test checks 21,740 original orders through nine labels. The four-point test uses integer arithmetic on 480 scaled tables, checking 15,716,160 pairings. The window tests include 144 pairs of exact perturbation identities. The proofs are independent of these tests.

\medskip
\hrule
\medskip
\lead{References and provenance.}
T.~S. Tomar, \href{https://hexagonmath.org/pdf/2612.00226v5\#page=28}{\emph{Euclidean prices for tensors and graphs}}, v5, Propositions 8.10--8.11 and Conjecture 10.3. The three-class proof is a precursor of the convex deficit argument used here.

M.~Grenfell, \href{https://hexagonmath.org/2612.02946v1}{\emph{Odd cycle complements in CAT(0) spaces}}, Theorem 1, for the sharp geometric comparison when $\tau=1$.

\lead{Origin of the problem.} Lukas K\"obis proposed the site restriction and communicated the formula, parity pattern, odd-cap classification and strict Ptolemy drop in \emph{Odd cycle complements with a bounded number of metric sites}. The present account gives a self-contained proof, including the even-cap equality family, the exact defect and the sharp stability exponent.

\smallskip
\href{https://github.com/macklpgr/odd-cycle-site-bounds/tree/v1}{Lean sources and finite checks} accompany this paper.
\end{document}